\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,graphicx}
\usepackage[unicode,bookmarksnumbered=true,hidelinks,pdfborder={0 0 0}]{hyperref}
\hypersetup{pdfauthor={Sławomir Dubiel},pdftitle={Minimal obstructions to multiple coverage of binary patterns under switching constraints},pdfsubject={Combinatorics. Preprint, version 0.3.}}
\newcommand{\claim}[1]{\par\addvspace{3pt}\noindent\textbf{#1.}\enspace}
\newcommand{\proof}{\par\noindent\textit{Proof.}\enspace}
\newcommand{\qed}{\unskip\nobreak\hspace{0.85em plus 1fill}\(\square\)}
\newcommand{\FF}{\mathcal F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\KG}{\mathrm{KG}}
\newcommand{\kl}[1]{\{1,\ldots,#1\}}

\title{Minimal obstructions to multiple coverage of binary\\ patterns under switching constraints}
\author{Sławomir Dubiel\\Independent researcher\\\href{mailto:slawomir.dubiel@gmail.com}{\mdseries\upshape slawomir.dubiel@gmail.com}}
\date{28 December 2026\quad{\small Preprint v0.3\quad\href{https://doi.org/10.5281/zenodo.25724068}{doi:10.5281/zenodo.25724068}}}
\begin{document}
\maketitle\thispagestyle{plain}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{4pt}
\begin{abstract}
A test plan visits binary configurations satisfying a 2-CNF formula. At most $c$ coordinates may change in a step, and every prescribed pattern must occur at least $\lambda$ times among $h$ readings. We bound the size of an inclusion-minimal infeasible family of requirements independently of the number of coordinates. For $h\ge 2\lambda$, the sharp bound on the number of active coordinates in a feasible instance is $D=c(h-\lambda)$. For fixed $h$ we give a polynomial-time procedure that selects a bounded subfamily while preserving all feasible trajectories after a common fixing of inactive coordinates. With $H=h-1\ge 2$ and $\lambda=1$, the maximum obstruction size for patterns on at most two coordinates is of order $(cH)^2$, uniformly in both parameters. With unrestricted pattern width its logarithm is of order $H\log(c+1)$. We also determine exact values for five readings and one change per step by a combinatorial argument, and give bounds for repeated sessions, including formulas with at most three occurrences per variable.
\end{abstract}

\section{The unrestricted cube}\label{sec:freeintro}

A pattern prescribes values on a subset of the coordinates. For example, $1{*}0$ specifies the subcube $\{100,110\}$. A reading hits all patterns containing its state. We count times, so two readings at the same state can give two hits.

A family of subcubes of $\{0,1\}^n$ is a \emph{minimal obstruction} if no sequence of $h$ points hits each subcube at least $\lambda$ times, but deleting any one requirement makes such a sequence possible. Let $B(n,h,\lambda)$ be the largest size of a minimal obstruction, with maximum zero if there is none. Size, time and multiplicity parameters are positive integers unless stated otherwise.

\claim{Theorem 1} For fixed $h\ge 2\lambda$, as $n\to\infty$,
\begin{equation}\label{eq:main}
 B(n,h,\lambda)=\Theta_{h,\lambda}(n^{\,h-2\lambda+1}).
\end{equation}
For $h<\lambda$ the maximum is one. For $\lambda\le h<2\lambda$ it is two.

Sections~\ref{sec:active} and~\ref{sec:rank} give the upper bound. Section~\ref{sec:lists} gives the lower bound. We use this result as a benchmark. Section~\ref{sec:prior} explains how the exponent also follows by adapting earlier work on graph colouring. With five readings, for instance, the exponent drops from four to two when every pattern must survive one lost reading. This describes the size of a minimal certificate of failure. Requiring more hits can only reduce the set of feasible schedules.

\section{A bound on simultaneous changes}\label{sec:model}

Let $X\subseteq\{0,1\}^n$ be the nonempty set of solutions of a single 2-CNF formula. A clause forbids one value of a bit or one joint assignment to two bits. A literal specifies $x_i=0$ or $x_i=1$. Each requirement is a partial assignment on at most $d$ coordinates, called ports, and has an extension in $X$. We write $d=\infty$ when width is unrestricted.

A session is a sequence $x^1,\ldots,x^h$ in $X$ with free endpoints. Each of its $H=h-1$ steps satisfies
\[
 \operatorname{dist}_{\rm Ham}(x^j,x^{j+1})\le c,\qquad 1\le j<h.
\]
We allow waiting. A step is atomic, so legality is checked at its endpoints. No assertion is made about intermediate states under a sequential implementation. Each requirement must be hit at least $\lambda$ times. Equivalently, every pattern must remain covered after losing at most $\lambda-1$ readings, since all its hits can be removed if there are fewer.

Let $F(h,c,\lambda,d)$ be the largest size of a minimal obstruction over all $n\ge1$ and all such $X$, using this notion of feasibility. This is the least bound such that feasibility of every subfamily of at most that size guarantees feasibility of the entire family.

\claim{Theorem 2} If $h<\lambda$, then $F=1$. If $\lambda\le h<2\lambda$, then $F=2$. For $h\ge2\lambda$ write
\[
 D=c(h-\lambda),\qquad p=h-2\lambda+1,\qquad u=\min\{d,p,D\}.
\]
Then
\begin{equation}\label{eq:finite}
 2D+2\le F\le\max\left\{2D+2,\ \max_{1\le j\le u}2^j\binom Dj\right\}.
\end{equation}
For $d=1$ or $h=2\lambda$ the answer is exactly $2D+2$. For fixed $h,\lambda,d$ with $h\ge2\lambda$ and increasing $c$,
\begin{equation}\label{eq:c}
 F(h,c,\lambda,d)=\Theta_{h,\lambda,d}\bigl(c^{\min\{d,p\}}\bigr).
\end{equation}

\claim{Theorem 3} With absolute implicit constants, for all $H,c\ge1$,
\begin{equation}\label{eq:uniform}
 \log F(H+1,c,1,\infty)=\Theta\bigl(H\log(c+1)\bigr).
\end{equation}
The lower bound holds in the free cube. Here pattern width may increase. For fixed width, \eqref{eq:finite} gives a polynomial bound in $D$.

\section{How many ports must change?}\label{sec:active}

\claim{Lemma 1} A set of literals has a common extension in $X$ if and only if every subset of size one or two does.

\proof Suppose a minimal nonextendible set contains at least three literals. Take three solutions, each meeting all but a different one of three specified literals. Their coordinatewise majority meets the whole set. If it falsified a binary clause, at least two solutions would falsify each literal of that clause, so one solution would falsify both. Unit clauses are immediate.\qed

For $h<\lambda$ even one requirement is impossible. For $\lambda\le h<2\lambda$ the hit sets of any two requirements must intersect. If all pairs are feasible, Lemma~1 applied to the union of their literals gives a common state that can be repeated. The two opposite values of a free bit attain the bound. This proves the short cases in both theorems.

\subsection{Fixing the inactive coordinates}

The closure of a requirement consists of all literals true in every legal extension. A port is \emph{active} if both signs occur in the union of the closures. Write $M$ for the active set and $m=|M|$.

\claim{Lemma 2} The inactive ports can be fixed throughout a session by one choice that preserves legality and every hit of a requirement of the family, even after any subfamily is removed. No step gains a change.

\proof Collect all inactive literals occurring in the closures. No two conflict, since a literal forcing the opposite of another would make the latter port active. By Lemma~1 choose a common legal extension and retain its inactive coordinates. Every sign of an active port occurs in some closure, so it is compatible with every fixed inactive value. Otherwise that closure would also force the opposite inactive value. Apply Lemma~1 to the active projection of each state together with the fixed values. Every inactive literal of every requirement is now true throughout.\qed

\subsection{A sharp budget for active ports}

Assume $h\ge2\lambda$ and set $r=\lambda-1$. Each active port of a feasible family must take both values at least $\lambda$ times. Steps $r+1,\ldots,H-r$ contain at most $c(H-2r)$ changes. A port that never changes in these middle steps must change at least twice, as a single change outside them leaves one sign confined to the first or last $r$ readings. Counting middle changes twice gives
\begin{equation}\label{eq:D}
 2m\le cH+c(H-2r),\qquad m\le c(h-\lambda)=D.
\end{equation}
For $m>D$, take two requirements witnessing opposite signs on each of $D+1$ ports. These at most $2D+2$ requirements are already infeasible.

Conversely require both signs on each of $D+1$ free ports. On deletion of a requirement, fix its port at the remaining sign. Start the other $D$ ports at zero. Switch $c$ fresh ports at every middle step. For each $j=1,\ldots,r$ use a separate group of $c$ ports switching at $j$ and $j+h-\lambda$. This uses exactly $c(H-2r)+cr=D$ ports. A single switch gives at least $\lambda$ readings on each side. A double switch gives $h-\lambda$ readings between switches and $\lambda$ outside. This proves sharpness and the lower bound in~\eqref{eq:finite}.

\section{An upper bound by linear independence}\label{sec:rank}

Consider a minimal obstruction $\FF=\{P_1,\ldots,P_s\}$ with $1\le m\le D$. For $m=0$ Lemma~2 would give feasibility. For each $i$ fix a trajectory $W_i$ meeting all requirements except $P_i$, with inactive coordinates fixed as in Lemma~2 for the whole family. It must still miss $P_i$ at least $h-\lambda+1$ times.

\subsection{Private witnesses}

If an active literal occurs only in the closure of $P_i$, let $T_i$ be the singleton containing one such literal. Otherwise, on $W_i$ each active port takes both values at least $\lambda$ times. For every active literal $b$ let $A_b$ be its set of false times on this trajectory. These sets depend on $i$.

Among the original literals of $P_i$ on $M$, choose a smallest subset $T_i$ with $|\bigcup_{b\in T_i}A_b|\ge h-\lambda+1$. The inactive literals are always true. A first literal contributes at least $\lambda$ times, and while the threshold has not been reached one can always add a literal contributing a new time. Thus $|T_i|\le\min\{d,h-2\lambda+2\}$. No $T_i$ lies in the closure of another requirement. Such containment would give $T_i$ at least $\lambda$ hits on $W_i$, or contradict privacy in the singleton case. Since $T_j$ lies in the closure of $P_j$, the sets $T_i$ form an antichain.

\subsection{Reducing the top level}

Put $k=p+1=h-2r$. Fix $i$ with $|T_i|=k$, if any. Each $b\in T_i$ has exactly $r+1$ false times. A larger set could be extended to $h-r$ false times with at most $k-1$ literals. Each of these $k$ sets also has a private time outside the union of the others, by minimality.

For every active literal $b$ choose $r+1$ times from $A_b$. On those positions define $v_b\in\QQ^h$, zero elsewhere, by
\begin{equation}\label{eq:mom}
 \sum_{t=1}^h v_b(t)=1,\qquad \sum_{t=1}^h t^a v_b(t)=0\quad(1\le a\le r).
\end{equation}
The Vandermonde matrix is invertible. At a selected $t$ the coefficient is $\prod_{u\ne t}(-u)/(t-u)$ over the other selected times, hence nonzero, including the empty product.

The vectors indexed by $T_i$ are independent by their private times. For $j\ne i$ with $|T_j|=k$, the supports of the corresponding vectors lie on at most $h-\lambda=k+r-1$ times since $W_i$ hits $P_j$ at least $\lambda$ times. On $z$ positions the homogeneous equations in~\eqref{eq:mom} have rank $\min(z,r)$, as the nodes are nonzero and distinct. The kernel has dimension at most $k-1$, giving dependence.

\claim{Lemma 3} The boundaries of the sets $T_i$ of size $k$ are linearly independent over $\QQ$.

\proof Order the literals. In the space with basis $e_b$ for the active literals put, for $T=\{b_1<\cdots<b_k\}$,
\[
 \partial T=\sum_{\nu=1}^k(-1)^{\nu-1}
 e_{b_1}\wedge\cdots\wedge\widehat{e_{b_\nu}}\wedge\cdots\wedge e_{b_k},
\]
where a hat indicates omission. Define $f_i(e_b)=v_b$ using $W_i$, and let $\sigma$ sum coordinates in $\QQ^h$. Since $\sigma(v_b)=1$, the image under $\bigwedge^{k-1}f_i$ of $\partial T$ is the contraction of $v_{b_1}\wedge\cdots\wedge v_{b_k}$ by $\sigma$. For $T_j$, $j\ne i$, it vanishes by dependence. For $T_i$ it is nonzero because the products omitting one of the independent vectors are independent. Applying this map to a putative relation forces the coefficient of $\partial T_i$ to vanish. Repeat with the separate map for each $i$.\qed

\subsection{Counting the antichain}\label{sec:chain}

Take a nonsingular minor of full row size in the matrix of these boundaries. A nonzero determinant term assigns each top set a distinct face of size $k-1$. Replace each such set by its face. No face can contain a smaller private set, since its original set would have contained it. This leaves an antichain on levels $1$ to $\min(m,d,p)$.

Choose a uniform ordering of the $m$ ports and an independent fair sign per port. The chain of signed prefixes contains a particular signed $j$-set with probability $1/(2^j\binom mj)$. Its expected number of hits in the antichain is at most one. This proves the upper bound in~\eqref{eq:finite}. Using $m\le n$ gives the upper bound in~\eqref{eq:main}. For $\lambda=1$ we have $D=Hc$, $p=H$ and
\[
 2^j\binom{Hc}{j}\le(2eHc/j)^j\le(2ec)^H\qquad(1\le j\le H),
\]
by monotonicity of $x\log(2eHc/x)$ on this interval. Together with $2Hc+2$ this proves the upper bound in~\eqref{eq:uniform}.

\subsection{Selecting a subfamily before searching for a trajectory}\label{sec:reduce}

\claim{Algorithmic consequence} For fixed $h\ge2\lambda$, one can select in polynomial time at most the right side of~\eqref{eq:finite} requirements. Every feasible trajectory for the selection becomes feasible for the full input after a common fixing of inactive ports.

\proof Compute closures for the entire input by testing each candidate literal with its negation added to the 2-CNF formula and the requirement. Use Lemma~2 for the full family. If $m=0$, select nothing. If $m>D$, use the witnesses from Section~3.2. Otherwise let $S(P)$ consist of the original active literals of $P$ and take $k=p+1$.

\begin{enumerate}
\item Choose a basis from the boundaries of all $k$-subsets $T$ of the sets $S(P)$. For each basis element retain its label $T$ and one corresponding requirement $P$.
\item In descending order $j=p,\ldots,1$, inspect all $j$-subsets of every $S(P)$. At level one include every sign of every active port, including signs from closures. If no retained requirement forces the whole set, retain the set as a label and select one requirement whose closure contains it.
\end{enumerate}
Remove duplicate requirements. The labels form an antichain since a later label cannot contain an earlier, strictly larger label and cannot be contained in any earlier label. Independence at the top level allows the same minor and chain argument as above.

Fix a trajectory for the selection and freeze the inactive ports. Each active sign is hit at least $\lambda$ times by level one. If $P$ falls short, take a smallest subset $T$ of $S(P)$ with fewer than $\lambda$ hits. As before, $|T|\le k$. For $|T|\le p$ a selected requirement forces all of $T$, a contradiction. For $|T|=k$ the map of Section~4.2 on this trajectory sends $\partial T$ to a nonzero vector by privacy. It kills every basis boundary because the corresponding requirement has at least $\lambda$ hits. This contradicts linearity. With $h$ fixed the matrix has polynomial size and entries in $\{0,1,-1\}$. Elimination over $\QQ$ has polynomial bit complexity.\qed

For $h=5$, $c=\lambda=1$ and $d=2$, the algorithm selects at most $4\binom42=24$ requirements. If infeasible, the selection contains a minimal obstruction of size at most 12 by Corollary~4. The first number bounds the list passed to a search procedure. The second bounds a conflict inside it.

\section{A lower bound for a fixed number of readings}\label{sec:lists}

Take $h>2\lambda$ and $m_0=\min(d,p)\ge2$. For every $N\ge1$ we construct $N^{m_0}$ indispensable requirements of width $m_0$ on $O_{h,\lambda}(N)$ ports, with auxiliary requirements of width one. Choosing $N$ proportional to $c$ then lets us change every port in one step.

\subsection{Anchors and lists of times}

Give each auxiliary vertex its own port and require at least $\lambda$ readings with value one. An edge forbids simultaneous ones at its endpoints. From any feasible session select $\lambda$ times per vertex when its bit is one. Adjacent vertices have disjoint selections.

Let $|\Omega|=h$. For each $\lambda$-subset $S$ of $\Omega$ make an anchor $a_S$. Joining disjoint labels gives the Kneser graph $\KG(h,\lambda)$.

\claim{Lemma 4} The times can be named by the elements of $\Omega$ so that the selection for every $a_S$ is exactly $S$.

\proof At any time the selected anchors form an intersecting family. By the Erd\H{o}s--Ko--Rado theorem and its equality case~\cite{ekr,gund}, its size is at most $\binom{h-1}{\lambda-1}$, with equality only for a full star since $h>2\lambda$. For $\lambda=1$ this is immediate. The total is
\[
 \lambda\binom h\lambda=h\binom{h-1}{\lambda-1},
\]
so every time gives a star. If $b_i$ stars have centre $i$, then $\sum_{i\in S}b_i=\lambda$ for every $S$. Exchanging one element shows that all $b_i$ are equal. Their sum is $h$, so each is one.\qed

To impose a list $L$ of allowed times with $|\Omega\setminus L|\ge\lambda$, join the vertex to all anchors labelled by $\lambda$-subsets of the complement. Every forbidden time lies in such a subset. Extra activations of anchors could only impose more restrictions. Our witnesses use exactly the selected times.

\subsection{A chain forcing a choice}

Write $\Omega=A\mathbin{\dot\cup} B\mathbin{\dot\cup} R$ with $|A|=|B|=\lambda-1$ and $R=\kl{p+1}$. In group $j$, $1\le j\le m_0$, take $b=j+1$ and $a\in R\setminus\{j,b\}$. The symbols in Table~\ref{tab:gadget} are local to the group.

\begin{table}[htbp]
\centering
\caption{Vertices and allowed times in group $j$.}\label{tab:gadget}
\begin{tabular}{@{}ll@{}}
\toprule
Vertices & Allowed times\\
\midrule
$v_i$, $1\le i\le N$ & $B\cup\{j,b\}$\\
$s_0$, $s_N$ & $B\cup\{j\}$, $B\cup\{a\}$, respectively\\
$s_i$, $1\le i<N$ & $B\cup\{j,a\}$\\
$z_i$, $1\le i\le N$ & $A\cup\{j,b,a\}$ if $h\ge2\lambda+2$\\
\bottomrule
\end{tabular}
\end{table}

Join $z_i$ to $v_i,s_{i-1},s_i$. When $h=2\lambda+1$ the complement of the proposed list for $z_i$ is too small, so leave $z_i$ unrestricted. All other lists can be imposed.

\claim{Lemma 5} In every group some $v_i$ selects time $j$.

\proof Otherwise all $v_i$ use $B$ and $b$. This leaves at most $A\cup\{j,a\}$ for $z_i$, even without its list when $R=\{j,b,a\}$. Thus $z_i$ uses at least one of $j,a$. If it uses both, neither neighbouring $s$ has enough times. Otherwise both must take $B$ and the same remaining time. Equality propagates along the chain, contradicting the different endpoint lists.\qed

\subsection{Indispensable requirements}

Add bits $x_{j,i}$ and let $v_i$ in group $j$ force $x_{j,i}=0$ when active. Using the anchors, restrict ones of every $x_{1,i}$ to $A\cup\kl{m_0}$, whose complement has size at least $\lambda$. For each tuple $(i_1,\ldots,i_{m_0})\in\kl{N}^{m_0}$ require
\begin{equation}\label{eq:tuple}
 x_{1,i_1}=x_{2,i_2}=\cdots=x_{m_0,i_{m_0}}=1 .
\end{equation}
Each requirement individually extends to a state by switching off unspecified bits. Choosing an index from Lemma~5 in each group gives a tuple blocked at all times $1,\ldots,m_0$. Only the $\lambda-1$ times in $A$ remain.

Delete the tuple $(u_1,\ldots,u_{m_0})$. In group $j$ give each $v_i$ and $s_i$ the times in $B$ and one additional time as follows.
\[
 v_{u_j}\mapsto j,\qquad v_i\mapsto b\quad(i\ne u_j),\qquad
 s_i\mapsto\begin{cases}j&i<u_j,\\ a&i\ge u_j.\end{cases}
\]
Give $z_i$ the times in $A$ and one time in $\{j,b,a\}$ unused by its neighbours. For $i=u_j$ the time $b$ is free. Elsewhere the neighbouring $s$ vertices agree. Turn on all allowed $x$ bits.

Any other tuple is hit throughout $A$ and at the \emph{first} index $j$ where it differs from the deleted tuple. Outside $B$, its chosen $v$ vertices in earlier groups use earlier times, the one in group $j$ uses $j+1$, and those in later groups use later times. This leaves $j$ free.

Every minimal obstruction within this family therefore contains all $N^{m_0}$ requirements~\eqref{eq:tuple}. The auxiliary requirements need not all be indispensable. The linear port count proves the lower bound in~\eqref{eq:c}. For $h=2\lambda$ or $d=1$ use~\eqref{eq:finite}.\qed

\subsection{Passage to the free cube}\label{sec:free}

For Theorem~1 set $m_0=p$. Give each edge between auxiliary vertices a bit. The endpoint patterns specify opposite signs and other patterns leave that bit free. Whenever an auxiliary vertex forbids a one on $x_{j,i}$, specify zero there in its pattern. Keep~\eqref{eq:tuple} unchanged.

A selection at one time is realizable precisely when the specified signs agree. Every conflict appears as opposite signs on a common bit, and every consistent assignment extends freely. Both the contradiction and the deletion witnesses carry over. Local edges, edges to the fixed set of anchors and the $x$ bits together use $O_{h,\lambda}(N)$ coordinates. Choose $N$ proportional to $n$ and leave any remaining coordinates free.

When $h=2\lambda$, encode an odd cycle of length proportional to $n$ with one bit per edge. Adjacent vertices need complementary sets of $\lambda$ times. An odd cycle forbids this, but deleting any vertex allows two alternating sets. This proves the linear bound and completes Theorem~1.\qed

\claim{Graph formulation} Equivalently, $B(n,h,\lambda)$ is the maximum order of a graph that admits an assignment of $\lambda$ out of $h$ colours per vertex, disjoint on each edge, after any vertex deletion but not before, subject to a cover of its edges by at most $n$ bicliques. One coordinate separates patterns requiring opposite values. Conversely, use one bit per biclique with opposite signs on its sides. Each independent class of patterns has a common extension. The correspondence between subcubes and graphs is classical~\cite{jm}.

\section{Uniform bounds as the number of steps grows}\label{sec:uniform}

We prove the lower bound in~\eqref{eq:uniform}. Section~\ref{sec:lists} used a number of anchors depending on $h$. Here we count the bits changed at each step explicitly.

\subsection{A clock for large steps}

Take $c\ge48$, $H\ge2$, $\lambda=1$, $m_0=H$ and $N=\lfloor(c-2)/22\rfloor\ge c/48$. In the free cube replace edges to anchors by $h$ clock bits. Require each of the $h$ words with exactly one clock bit set. They use all readings once each. An auxiliary pattern with list $L$ requires zeros outside $L$ on the clock. Each tuple pattern also requires zero on the last clock bit to exclude time $h$.

In group $j$ set $b=j+1$ and $a=j+2$ cyclically in $\kl h$. Each local edge has its own bit with one required at its $z$ endpoint and zero at the other. As in Section~\ref{sec:free}, $v_i$ in group $j$ requires zero on $x_{j,i}$. Lemma~5 again forces a tuple to be missed.

In the deletion witness, an edge bit is one only at the time assigned to its $z$ endpoint. A bit $x_{j,i}$ is zero only at the time of $v_i$. Each time belongs to at most three triples $\{j,b,a\}$. This gives at most $3N$ activations of $z$, hence $9N$ ones on edge bits, at most $2N$ zeros on $x$ bits and one clock bit set. The distance between any two states is at most
\[
 2(9N+2N+1)=22N+2\le c.
\]
There are at least $(c/48)^H$ indispensable requirements. For $c\ge48^2$ this gives the lower bound in~\eqref{eq:uniform}. For $H=1$ use~\eqref{eq:finite}.

\subsection{Small steps and long sessions}\label{sec:diamonds}

Set $(L,d_0)=(4,3)$ for $c=1$ and $(L,d_0)=(2,c+1)$ for $c\ge2$. In either case $cL=2d_0-2$. Form a chain of $g$ diamonds, each a $K_4$ missing the edge between its left and right ends. Bridge each right end to the next left end. The maximum degree is three. Starting at the first left end $v$ gives at least $2^g$ distinct Hamiltonian path edge sets, since the two internal vertices in each diamond can be visited in either order.

\begin{figure}[htbp]
\centering
\includegraphics[width=.93\linewidth]{diamonds.pdf}
\caption{A chain of three diamonds. The solid edges form one Hamiltonian path. The dashed edges belong to the graph but are unused by this path.}
\end{figure}

Give each edge a bit. The anchor at a vertex $w$ is a full state with ones at its incident edges and enough private bits to reach weight $d_0$. Require visits to all anchors. Adjacent anchors are at distance $2d_0-2$ and nonadjacent ones at distance $2d_0$. The former need $L$ steps, the latter more.

With $H_0=L(4g-1)$ steps the first visits must follow a Hamiltonian path. There is no time before or after these visits. Each segment changes $cL$ distinct bits, so the common one persists throughout it.

For every Hamiltonian path edge set $T$ add a requirement of zeros on all edges in $T$, leaving other bits free. A trajectory in order $T$ never hits it. After deleting this requirement, follow $T$. On each segment first clear all ones except the common one and then turn on the remaining bits of the next anchor. Each phase takes $L/2$ steps. At the midpoint the only one is on the traversed edge $e$. For any $T'\ne T$ choose $e\in T\setminus T'$. This midpoint hits the requirement for $T'$.

\subsection{Fitting an arbitrary length}

For $H\ge32$ take $g=\lfloor(H/L+1)/4\rfloor$ and $R=H-H_0$. If $R=0$ the construction is complete. Otherwise add $Rc$ bits set to zero in all old anchors. Require a new anchor $v'$ agreeing with $v$ on the old bits and set to one on all new bits. Use zero requirements only for paths with endpoint $v$, still only on edge bits.

Going from $v'$ to any old anchor costs $R$ steps plus the cost from $v$. Replace $v'$ by $v$ in the order of first visits. Even after merging any consecutive duplicate, the cost is at least $H_0$. The original order costs an extra $R$ per neighbour of $v'$ in the order. The budget $H_0+R$ forces $v'$ to be an endpoint immediately next to $v$. Otherwise an extra transition between distinct old anchors would remain.

Only the new bits change on the extra segment. The bit of the path edge incident to $v$ stays on. The obstruction and all the deletion witnesses therefore persist. Since $g\ge H/32$, we have $\log F\ge (H/32)\log 2$. For $c<48^2$ the factor $\log(c+1)$ is bounded. For the remaining bounded values of $H$ use~\eqref{eq:finite}. Together with Section~\ref{sec:rank} this proves Theorem~3.\qed

\subsection{Pair requirements}\label{sec:pairs}

\claim{Corollary 1} On $n\ge2$ free ports, for $h=2n-1$ and $c=\lambda=1$, all $4\binom n2$ pair patterns form a single minimal obstruction.

\proof Every port must change. Two ports changing just once each visit at most three pairs of values. At least $2n-1$ changes are needed, but only $2n-2$ are available. After a deletion, permute ports and complement signs to make the deleted pattern $11$ on $A,B$. Start with only $A$ on. Turn on the other ports except $B$ one by one, turn off $A$, turn on $B$, then turn off the other ports in the order in which they were turned on. On $A,B$ we see $10,00,01$. Every other port takes both values with each value of $A$ and of $B$. Two such other ports see all four combinations by the identical orders of activation and deactivation. For $n=2$ only $10,00,01$ remains.\qed

For three ports a witness after deleting $11{*}$ is
\[
 100\longrightarrow101\longrightarrow001\longrightarrow011\longrightarrow010.
\]

\subsection{A joint bound for every length and step size}\label{sec:quadratic}

Write $F_0$ for the free-cube analogue of $F$ with the same step bound. Width two includes singletons.

\claim{Corollary 2} For $H\ge2$, $c\ge1$ and $D=cH$,
\[
 \frac{D^2}{144}\le F_0(H+1,c,1,2)\le F(H+1,c,1,2)\le 2D^2 .
\]
For $H=1$ both values equal $2c+2$ by~\eqref{eq:finite}.

\proof For $D\ge2$ each of $2D+2,2D,4\binom D2$ is at most $2D^2$, proving the upper bound. For the lower bound we construct infeasible families with many individually indispensable requirements. Any minimal obstruction within a family must contain all of these.

\claim{At least three steps and $c\ge2$} Set $k=\lfloor(H-1)/2\rfloor$ and $s=H-1-k$. Among $Hc$ ports choose disjoint groups $X,Y$ of sizes $kc+1,sc+1$, leaving $c-2$ other ports. Require both signs on every port, so each switches exactly once.

Fix $r_*\in X$. Require $00,11$ on every pair $(r_*,x)$ with $x\in X\setminus\{r_*\}$ and $01,10$ on every $(r_*,y)$ with $y\in Y$. With one change per port the only opposite corners visited on a pair are its initial and final states. Reversing time if necessary, all of $X$ increase and all of $Y$ decrease.

Require $11$ on every pair in $X\times Y$. After $k$ steps some $x$ is still zero. After $k+1$ steps some $y$ is already zero because only $sc$ changes remain. They never share a one. After deleting that pair requirement, activate $X$ except $x$ in $k$ steps. Next switch $x,y$ and the $c-2$ other ports. Turn off the rest of $Y$ in $s$ steps. The states bracketing the middle step give every remaining $11$. The endpoints give the orientation requirements. This yields $(kc+1)(sc+1)\ge D^2/16$ indispensable requirements since $k,s\ge H/4$.

\claim{One change per step} For even $H=2n-2$ use Corollary~1. For odd $H=2n-1$ add two singleton requirements for the two signs of a fresh port to all pair patterns on the $n$ old ports. This needs $2n$ changes. Deleting any pair pattern allows the trajectory of Corollary~1 followed by one change of the fresh port. The $2n(n-1)$ indispensable pairs give $H(H+2)/2$ for even $H$ and $(H^2-1)/2$ for odd $H$, both at least $4H^2/9$.

\claim{Two steps and $c\ge5$} Force the three clock states $100,010,001$, named $\alpha,\beta,\gamma$, in some order. Require $10,01,00$ on the first two bits, a one on the third and a zero on the third paired with a one on each of the first two. Add $f=\lfloor c/2\rfloor$ copies of each of the first two bits. At each reading force the correct value on each copy by pairing it with the identifying clock one.

The distance between $\alpha$ and $\beta$ is at least $2+2f>c$, placing $\gamma$ in the middle. Split $M=c-f-1\ge2$ more ports as evenly as possible into $X,Y$. Similarly require zeros on both groups at $\gamma$, ones on $X$ at $\alpha$ and ones on $Y$ at $\beta$. Add all $11$ requirements on $X\times Y$. The clock and copies use $f+2$ changes per step, leaving $M-1$. Thus at $\alpha$ some $y$ is zero and at $\beta$ some $x$ is zero. This pair misses $11$. After deleting its requirement omit exactly those two ones. The number of indispensable requirements satisfies
\[
 |X|\,|Y|=\lfloor M^2/4\rfloor\ge (M+1)^2/9\ge c^2/36=D^2/144.
\]
The first inequality is tight for $M=2$ and follows from $(M^2-1)/4$ for $M\ge3$. When $H=2$ and $c\le4$, Section~3.2 gives $4c+2\ge D^2/144$.\qed

\section{Sessions and loss of measurements}\label{sec:loss}

Sessions are separate experiments. Their starting states are free and transitions between sessions have no cost. We distinguish two ways of specifying robustness.

\claim{Hits in distinct sessions} Assume $1\le\lambda\le h$. For $\lambda>h$ the minimum number of sessions for a nonempty list is $+\infty$. Fix $h,c,\lambda$. Form the hypergraph on the requirements whose edges are the minimal obstructions. Suppose each requirement needs at least $\lambda$ hits in each of at least $s+1$ sessions. The minimum number of sessions is the fewest colours in an assignment of $s+1$ distinct colours per vertex in which no edge has a colour common to all its vertices.

Indeed, choose witnessing sessions for each vertex. Conversely, each colour class is feasible in one session since it contains no minimal obstruction.

\claim{A shared loss budget} Fix $M>s$ sessions. Up to $s$ whole sessions and at most $r$ individual readings in total from the remaining sessions may be lost. We want every pattern to retain a hit. This is equivalent to the existence of a matrix $z_{ij}\in\{0,\ldots,h\}$ with two properties. Each column $j$ is jointly realizable in a session with at least $z_{ij}$ hits of each requirement $i$. Sorting each row in decreasing order gives
\begin{equation}\label{eq:loss}
 z_{i,(1)}\ge\cdots\ge z_{i,(M)},\qquad \sum_{j=s+1}^M z_{i,(j)}\ge r+1 .
\end{equation}
For necessity take actual counts. After removing the best $s$ sessions for a pattern, at least $r+1$ hits must remain or all can be erased. Conversely any common choice of lost sessions leaves at least $r+1$ hits in every row, so losing up to $r$ readings leaves at least one. Three sessions with one hit each tolerate the loss of one session and one reading.

\subsection{Unequal multiplicities within one session}

\claim{Theorem 4} Let the positive demands be $\ell_i\le h$ and let $\lambda_0=\min_i\ell_i$. For $h\ge2\lambda_0$ put $D=c(h-\lambda_0)$ and $p=h-2\lambda_0+1$. Every minimal obstruction has size at most
\begin{equation}\label{eq:hetero}
 \max\left\{2D+2,\ \sum_{j=1}^{\min(d,p,D)}2^j\binom{D}{j}\right\}.
\end{equation}
For $h<2\lambda_0$ a conflicting pair suffices.

\proof For $m>D$ apply~\eqref{eq:D}. For $m\le D$ choose a smallest $T_i$ giving $h-\ell_i+1$ failures on $W_i$, with exceptional singletons as in Section~\ref{sec:rank}. Otherwise the first literal gives at least $\lambda_0$ failures, so
\[
 |T_i|\le\max\{1,h-\ell_i-\lambda_0+2\}.
\]
Thus size $p+1$ requires $\ell_i=\lambda_0$. Within each layer of equal demand the sets form an antichain. Before shortening they are distinct even between layers. If $T_i=T_j$ and $\ell_i\le\ell_j$, then $W_i$ hits $T_i$ at least $\ell_i$ times, a contradiction. An exceptional singleton is private by definition.

Shorten sets of size $p+1$ as in Section~\ref{sec:chain}. The boundary argument applies since all other demands are at least $\lambda_0$. Each resulting face has exactly $\lambda_0$ hits on its own trajectory. Minimality gives at least this many. Its first literal gives $\lambda_0$ failures and each subsequent literal has a private time, for at least $\lambda_0+p-1=h-\lambda_0$ failures. Thus the face cannot be the private set of a higher-demand requirement met on the same trajectory. Within the lowest layer the minor argument already prevents collisions. Sum the sizes of the levels. When $h<2\lambda_0$ use Lemma~1 as in Section~\ref{sec:active}.\qed

Bound~\eqref{eq:hetero} controls the size of a certificate that one column is infeasible. Finding a good assignment to all columns is a separate problem.

\section{Relation to earlier work}\label{sec:prior}

\subsection{Graph colouring and the unrestricted exponent}

For $h>2\lambda$, Theorem~6.3 in the full version of Berkman and Haviv~\cite{bh} reduces a $\KG(h,\lambda)$-colouring instance to a graph with $O_{h,\lambda}(\tau^{h-2\lambda+1})$ vertices, where $\tau$ is the minimum vertex cover size. The parameter in~\eqref{eq:main} is the biclique cover number. On $K_{a,a}$ these parameters are $a$ and one, respectively. Equivalence of decision instances alone also leaves open how many original requirements are indispensable.

\claim{Transferring the upper bound} For $h>2\lambda$ one can recover the order of the upper bound in~\eqref{eq:main} from the proofs of Lemma~3.2(4) and Theorem~3.11 and from Theorem~6.4 in~\cite{bh}. The key property is extension of a fixed colouring of the vertex cover. If it extends after reduction, it extends before reduction. In the proof of Theorem~3.11, neighbourhoods are first replaced by small subsets and a polynomial basis is then selected. Each step restores the omitted constraints while keeping the colours on the cover.

Fix the active ports and inactive values from Lemma~2. Retain one requirement forcing each active sign. Form a bipartite graph with $h$ copies of each active literal on one side. On the other side join each requirement to all copies of its original active literals. The first side is a vertex cover of size at most $2hn$. Empty neighbourhoods may be ignored.

Apply the reduction of~\cite{bh} with target $\KG(h,\lambda)$. For every retained neighbourhood on the second side choose an original requirement whose neighbourhood contains it. Including the sign witnesses this selects $O_{h,\lambda}(n^{h-2\lambda+1})$ requirements. In any feasible plan for them each active literal is false at least $\lambda$ times. Colour its copies with $\lambda$-subsets of its false times covering all those times. One set per time suffices, with repetitions to fill unused copies.

Each retained neighbourhood has a common neighbour colour given by $\lambda$ hits on its chosen requirement. After extension every original neighbourhood has such a colour. It supplies $\lambda$ times outside the union of false times for the active literals of that requirement. Freezing inactive ports gives a plan for the whole family. Thus every requirement of a minimal obstruction must survive selection.

Equations~\eqref{eq:mom} adapt the Vandermonde construction of~\cite{bh}. Normalizing the sum to one allows boundaries to be used. Choosing distinct faces by a minor and counting the levels together gives~\eqref{eq:finite}, with explicit dependence on width and step size.

\claim{Transferring the lower bound} Take $h>2\lambda$, $k=h-2\lambda+2\ge3$ and $p=k-1$. We use the combinatorial construction in Section~4.2 of~\cite{bh}, particularly step~3 of the proof of Theorem~1.6 (p.~22 of the full version). We check the case $k=3$ as well. The direct proof in Section~\ref{sec:lists} additionally controls pattern width under binary restrictions.

Write $\operatorname{NAE}$ for the condition that the arguments are not all equal. Take $p$ groups of $N$ variables and a common variable $z$, set to zero by global complementation. Require a variable set to one in each group. For every tuple add
\[
 \operatorname{NAE}(z,\neg x_{1,i_1},\ldots,\neg x_{p,i_p}).
\]
Any choice of a one per group violates a tuple clause. Deleting any one tuple clause permits precisely its indicated variables to be switched on. Split the long group constraints $\operatorname{NAE}(z,x_{j,1},\ldots,x_{j,N})$ in linear size using
\[
 \operatorname{NAE}(U,V)
 \ \Longleftrightarrow\
 \exists y\,\bigl(\operatorname{NAE}(U,y)\land\operatorname{NAE}(\neg y,V)\bigr)
\]
for lists $U,V$ and a fresh variable $y$. For a clause longer than $k$ choose both lists of length at least two so both new clauses are shorter. Taking two literals at a time gives a ternary clause and shortens the other by one. Pad short clauses by repeating an argument.

For $h>2\lambda$ the graph $\KG(h,\lambda)$ is a nonbipartite projective core, as noted in the proof of Theorem~6.9 of~\cite{bh}. Proposition~4.1 and Lemma~5.10 there supply an inequality gadget and a set $T=\{a_1,\ldots,a_k\}$ with no common neighbour although every proper subset has one.

Fix all variables including auxiliaries. After normalizing the colours on a copy of the target, the variable gadget allows $a_j,a_{j+1}$ at position $j$, with cyclic indices. Opposite literals get different colours. Consecutive positive positions must differ, so choosing $a_{j+1}$ at $j$ forces $a_{j+2}$ at the next position. The cycle has exactly two consistent orientations even for $k=3$.

Only the third step depends on the clause list. Each clause has its own vertex. If all its literals agree, the neighbour colours exhaust $T$. Otherwise some cyclic consecutive pair goes from false to true, a colour repeats, and the neighbour colours have a common neighbour. Deleting the clause vertex gives the construction for the shortened formula on the same variable set. The restriction $k\ge4$ in Theorem~4.4 of~\cite{bh} concerns a compression size lower bound.

Every minimal noncolourable induced subgraph must therefore retain all $N^p$ tuple vertices. The remaining $O_{h,\lambda}(N)$ vertices cover all edges by their stars because clause vertices form an independent set. Section~\ref{sec:free} now gives the lower bound in~\eqref{eq:main} without complexity assumptions.

\subsection{Two disjoint sets of times}\label{sec:odd}

\claim{Corollary 3} For $n\ge2$ we have $B(n,2\lambda,\lambda)=2n-1$. For $n=1$ the value is zero.

The odd-cycle argument has an analogue in two-point piercing of boxes~\cite{ppw,bo}. See in particular Proposition~13 and Observations~14--15 of~\cite{bo}. In the binary cube one must also bound the number of edges covered by a single coordinate.

\proof Adjacent vertices of the conflict graph must receive complementary $\lambda$-sets of times. Feasibility is equivalent to bipartiteness. A vertex-minimal nonbipartite graph is a chordless odd cycle. It has no four-cycle and maximum degree two, so each biclique covers at most two edges. Its odd length is at most $2n-1$. A cycle of this length is covered by $n$ stars with alternating centres and two adjacent centres at closure. For one port repeat each sign $\lambda$ times.\qed

\subsection{Other connections and scope}

For $\lambda=1$ without a step limit in the free cube, feasibility means that an incomplete binary matrix can be completed using at most $h$ distinct rows~\cite{matrix}. The patterns are rows and hitting points fill blanks. Conversely the distinct completed rows give the points. For $\lambda>1$ repetitions also matter. Helly numbers for Hamming balls~\cite{balls} concern a common point for another class of sets.

In interconnect testing the number of simultaneously switching outputs can be limited by an SSOL parameter. Hollmann, Marinissen and Vermeulen~\cite{ssol} minimize test vector counts under such a Hamming distance constraint. Here the session length is fixed and we bound how many requirements can be indispensable to certify failure.

\claim{Scope} The unrestricted exponent in~\eqref{eq:main} is accessible by adapting previous methods. The main contributions considered here are the sharp active-port budget~\eqref{eq:D}, the finite bound~\eqref{eq:finite}, the joint dependence on $H,c$ in~\eqref{eq:uniform} and Corollary~2, and the construction of Appendix~\ref{sec:three}. Priority for these results remains open.

\clearpage
\appendix
\setlength{\parskip}{1.7pt plus .2pt}

\section{How many short sessions are needed for full coverage?}\label{sec:three}

Consider $n$ nonconstant ports under one 2-CNF formula. No two different ports are always equal or always opposite. Every legal pattern on $t$ ports must be hit in at least $L$ distinct sessions. Here $1\le t\le n$, $H\ge0$, $c,L\ge1$ and $q=\lceil n/c\rceil$. A session contains $H+1$ readings. Different sessions can follow identical trajectories.

\claim{Theorem 5} The worst-case minimum number $S$ of sessions over these formulas satisfies, for fixed $t$,
\begin{equation}\label{eq:sessions}
 S=\Theta_t\!\left(L\left(1+\frac{n^t}{1+H/q}\right)\right).
\end{equation}
The same order holds when each variable occurs at most three times in the input clauses, counting both signs together before logical closure.

\subsection{Transitions between legal states}

Gopalan et al.~\cite{gop}, Lemmas~4.3 and~4.9, discuss paths and Hamming distance in components of 2-CNF solution graphs. We give the argument for our assumptions with changes grouped into steps.

The implications for $a\vee b$ are $\neg a\Rightarrow b$ and $\neg b\Rightarrow a$. Let $U$ be the literals true at the target and false at the start. The implication graph induced on $U$ has no cycle other than loops. A cycle through different ports would force equivalence up to sign. Process successors before predecessors.

When $u\in U$ becomes true, every successor distinct from $u$ is already true. If a clause failed on turning off $\neg u$, its other literal would be a false successor of $u$. Tautologies can be removed in advance. Every intermediate state is legal. Grouping changes in batches of at most $c$ gives a path of at most $q$ steps.

Choose a full witness for each legal pattern, at most $2^t\binom nt$ in all. A session can accommodate $1+\lfloor H/q\rfloor$ consecutive witnesses if that many remain. Divide the list into such batches, repeat the schedule in $L$ separate rounds and fill unused times by waiting. This proves the upper bound in~\eqref{eq:sessions}.

\subsection{Many mutually distant patterns}

Let $a\ge2$ be a power of two and $b=a^2$. In each of $t$ independent groups make $b$ choice ports $y_{ij}$ for $1\le i,j\le a$. Each $y_{ij}$ forces $A_i$ and $B_j$, which control two disjoint address sections.

Starting at $(1)$, iterate
\[
 R\longmapsto\begin{pmatrix} R&R\\ R&-R\end{pmatrix}
\]
up to size $a$. The product with the transpose doubles on the diagonal at each step and stays zero off the diagonal. After mapping signs to bits any two different rows have distance $a/2$. Write $C$ for this binary array.

Mutually exclusive patterns have been used to bound the number of configurations, for instance in Theorem~1 of~\cite{kr}. Here we also need distance between their realizations.

In section $A$ make two separate signals $P_{\ell,0},P_{\ell,1}$ per position $\ell$, allowing both to be off. Add the implications
\[
 A_i\Rightarrow P_{\ell,C_{i\ell}},\qquad
 P_{\ell,z}\Rightarrow (x_{\ell,u}=z)
 \quad(1\le i,\ell,u\le a,\ z\in\{0,1\}).
\]
Use the first once per pair $(i,\ell)$ and the second once per triple $(\ell,z,u)$. Section $B$ has the same construction on its own ports. Two different choices in a group differ in at least one index, forcing opposite values on at least $a\cdot a/2=b/2$ terminal ports. Each individual choice is legal. Choosing one port set to one per group gives $b^t$ legal patterns of strength $t$. States realizing different such patterns have distance at least $b/2$.

\subsection{Three occurrences per variable and the cost of travel}

The original network has $O_t(b)$ ports and implications. Replace each intermediate positive node with incoming arcs, where needed, by two full binary trees. A tree with $s$ leaves has $s-1$ internal nodes and $2s-1$ nodes in total. The sum of leaf counts is at most twice the original arc count. Direct incoming paths from separate leaves to the first root, and outgoing paths from the second root to separate leaves. The first root implies the second. A signal without inputs only needs an outgoing tree and may remain a free source. Keep each choice port with two outputs and each terminal $x$ with its two incoming implications forcing opposite signs. Each arc gives one clause. Total degree at every new node is at most three and size remains $O_t(b)$.

Every original implication from a choice to a terminal is preserved. The positive network before the terminals is acyclic. Each single node forces consistent terminal values. A node in an incoming tree forces the same values as the replaced node, one in an outgoing tree at most a subset. Activate exactly its closure and choose terminal values accordingly. This excludes constant zeros. With the network off, terminal values are arbitrary, ruling out constant ones, permanent ties to terminals and opposite internal ports. Between any two internal nodes at least one direction has no path. Activating the corresponding closure without the other node rules out permanent equality.

For sufficiently large $n$ take the largest power of two $a$ with $C_0ta^2\le n$, using an absolute constant $C_0$ sufficient for the network. Pad with free ports to $n$. Then $b=\Theta_t(n)$. Observations of distinct special patterns are separated by at least $\lceil b/(2c)\rceil=\Omega_t(q)$ steps. A session therefore covers at most $O_t(1+H/q)$ different special patterns. We need at least $Lb^t$ pattern--session pairs and always at least $L$ sessions. This gives the lower bound in~\eqref{eq:sessions}. For the finitely many smaller $n$ adjust the constant and use $L$.\qed

The result concerns the worst case in this class. Few direct dependencies need not limit the number of indirect consequences of setting a port.

\section{Small instances and the exact result for five readings}\label{sec:comp}

The finite checks looked for counterexamples with $d=\infty$ and measured the effect of the step limit. No theoretical upper bound was used for pruning.

\subsection{Input and reproduction}

Number a state $x$ from 0 to 7 by its binary representation and encode a state set $U$ by $\sum_{x\in U}2^x$. For each nonempty $U$ list every unary or binary prohibition valid throughout $U$. Keep $U$ exactly when the conjunction of these prohibitions has solution set $U$. This is necessary and sufficient for 2-CNF definability.

The eight singleton relations are trivial for $\lambda\le h$. Permutations of ports and independent sign flips preserve distances and hits. The other 157 relations give 12 orbits. The pairs below give representative masks and orbit sizes.
\[
\begin{gathered}
 (3,12),\ (6,12),\ (7,24),\ (15,6),\ (23,8),\ (24,4),\\
 (25,24),\ (27,24),\ (31,24),\ (60,6),\ (63,12),\ (255,1).
\end{gathered}
\]
For each representative $X$, $2\le h\le8$ and $1\le\lambda\le\lfloor h/2\rfloor$ proceed as follows.
\begin{enumerate}
\setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}
\item Replace each of the $3^3$ patterns by its legal extension set. Omit the empty set and $X$ and identify equal sets.
\item For each word $W\in X^h$ compute the largest step $b(W)$ and the set $C(W)$ of patterns reaching $\lambda$ hits. For $c=1,2,3$ retain distinct masks $C(W)$ with $b(W)\le c$.
\item Enumerate all antichains of extension sets, including the empty one. Comparable sets cannot both be indispensable since a hit of the smaller set hits the larger.
\item For an antichain $A$ require $A\setminus C\ne\varnothing$ for every attainable mask $C$, and for each $a\in A$ require a mask with $A\setminus C=\{a\}$. Record the size and a witness for each maximum.
\end{enumerate}

\subsection{Results and scope of the checks}

Table~\ref{tab:comp} summarizes the results. A profile is a representative together with $h,\lambda,c$. Word counts do not multiply by the number of devices, step limits or replays. A word can occur in more than one relation.

\begin{table}[htbp]
\centering
\setlength{\belowcaptionskip}{5pt}
\caption{Largest minimal obstructions on three ports. Columns 3 to 5 give maxima over all 2-CNF relations and columns 6 to 8 cover the free cube. Zero means no obstruction.}\label{tab:comp}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{@{}cccccccc@{}}
\toprule
&&\multicolumn{3}{c}{All relations}&\multicolumn{3}{c}{Free cube}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}
$h$&$\lambda$& $c=1$& $c=2$& $c=3$& $c=1$& $c=2$& $c=3$\\
\midrule
2 & 1 & 4 & 6 & 5 & 4 & 6 & 5 \\
3 & 1 & 6 & 6 & 6 & 6 & 6 & 6 \\
4 & 1 & 7 & 5 & 5 & 7 & 5 & 5 \\
4 & 2 & 6 & 5 & 5 & 6 & 5 & 5 \\
5 & 1 & 12 & 6 & 6 & 12 & 6 & 6 \\
5 & 2 & 6 & 3 & 3 & 6 & 3 & 3 \\
6 & 1 & 8 & 7 & 7 & 8 & 7 & 7 \\
6 & 2 & 7 & 6 & 6 & 7 & 6 & 6 \\
6 & 3 & 3 & 5 & 5 & 3 & 5 & 5 \\
7 & 1 & 8 & 8 & 8 & 8 & 8 & 8 \\
7 & 2 & 7 & 4 & 4 & 7 & 4 & 4 \\
7 & 3 & 6 & 5 & 5 & 6 & 5 & 5 \\
8 & 1 & 2 & 2 & 0 & 0 & 0 & 0 \\
8 & 2 & 7 & 5 & 5 & 7 & 5 & 5 \\
8 & 3 & 3 & 3 & 3 & 3 & 3 & 3 \\
8 & 4 & 3 & 5 & 5 & 3 & 5 & 5 \\
\bottomrule
\end{tabular}
\end{table}

The enumeration covered $22\,048\,461$ representative--word pairs and $85\,210\,464$ triples after including $\lambda$. Among $815\,616$ antichain--profile pairs, $27\,463$ were minimal obstructions with their profiles. The maximum of 12 at $h=5$, $\lambda=c=1$ has masks
\[
 3,\ 5,\ 10,\ 12,\ 17,\ 34,\ 48,\ 68,\ 80,\ 136,\ 160,\ 192 .
\]
These are exactly the cube edges in Section~\ref{sec:pairs}. At $h=8$, $\lambda=1$ the free cube admits a full Gray path. Other relations can be disconnected at $c=1,2$.

\claim{Checks} The CPU updated hit masks for thresholds $1,\ldots,\lambda$. The Metal GPU counted unions of state visit times. SHA-256 digests of the full ordered outputs agreed, including steps of size three. The CPU check tested deletions and the GPU check used step four. Shared extension, mask reduction and antichain code could hide common errors. A clean replay matched all 192 jobs. The proofs do not rely on these checks.

\clearpage
\subsection{Five readings on any number of ports}\label{sec:five}

\claim{Corollary 4} For five readings and at most one change per step,
\[
 F(5,1,1,d)=
 \begin{cases}10 & d=1,\\12 & d\ge2,\end{cases}
 \qquad F(5,1,2,d)=8\quad(d\ge1).
\]
All values are attained in the free cube.

\proof Requiring both signs on $D+1$ ports gives lower bounds 10 and 8 by Section~3.2. For $\lambda=1$, $d\ge2$, Corollary~1 on three ports gives 12. Theorem~2 settles $d=1$. Assume $d\ge2$.

Let $m$ count the active ports of a minimal obstruction. For $m>D$ at most $2D+2$ sign witnesses suffice. For $1\le m<D$ use $m$ in place of $D$ in Section~\ref{sec:chain}. For $\lambda=1$ we have $m\le3$, giving at most 12 requirements. For $\lambda=2$ we have $m\le2$, giving at most four. The case $m=0$ is feasible. Only $m=D$ remains.

\claim{Private signs} Mark a requirement if its closure contains a sign of an \emph{active} port absent from every other closure. Assign one such sign to each of the $r$ marked requirements. These signs are distinct. Write $t$ for the number of unmarked requirements.

After deleting an unmarked requirement, take a trajectory meeting the rest. Freeze inactive ports by Lemma~2 for the full family. Both values of each active port are still forced at least $\lambda$ times each. The deleted requirement still falls short or the whole obstruction would be feasible.

Each unmarked requirement has at least two original active literals. Without any it would hold throughout after freezing. With only one, another requirement forcing the same sign would supply enough hits. Two identical sets of original active literals are also impossible since hits on one would meet the other. None of the $r$ assigned signs occurs in an unmarked requirement.

\claim{Two hits} Now $m=D=3$. For $t=0$ we have $r\le6$. For $t=1$ at least two signs remain unassigned, so $r\le4$. Suppose $t\ge2$. On the trajectory above every active port changes at least once. A port changing once must do so in step 2 or 3. Three such ports cannot fit in these two steps. The budget of four changes forces two ports to change once and the third in steps 1 and 4. Up to renaming and sign flips their histories are
\[
 A=01110,\qquad B=00111,\qquad C=00011.
\]
The five triples are distinct. Each of the remaining $t-1$ unmarked requirements thus fixes exactly two active ports. On $AB$ only $11$ repeats, on $AC$ only $10$, and on $BC$ both $00$ and $11$. With signs as subscripts these form the edges of a path
\[
 B_0\;-\;C_0\;-\;A_1\;-\;B_1\;-\;C_1.
\]
The $t-1$ distinct edges give a nonempty forest using at least $t$ signs. Including assigned signs yields $r+t\le6$. The value 8 comes from $m>D$.

\claim{One hit} Now $m=D=4$. For $t=0$ we have $r\le8$. Otherwise after deleting any unmarked requirement each port switches exactly once. The true times of each original active literal of the deleted requirement form a nonempty interval. These intervals have no common point, so two are disjoint. Choose the corresponding pair of signs.

Do this for every unmarked requirement. Its \emph{private trajectory} misses its pair and hits every other chosen pair. Thus the pairs are distinct. Write $S$ for their set and $u$ for the number of the eight signs absent from $S$. We have $t=|S|$ and $r\le u$. We prove
\[
 |S|+u\le12.
\]
Only the private trajectory property matters, so drop the prohibitions and allow time reversal. Projecting onto some ports and suppressing consecutive repetitions preserves hits and misses there. If a trajectory hits $X_a$ with both values of $Y$, then $X_a$ holds immediately before and after the switch of $Y$ by the interval property.

For $u=3$ two of the five used signs are on one port, so $|S|\le\binom52-1=9$. For $u\ge4$ use $\binom{8-u}{2}+u\le12$. Suppose towards a contradiction that $u\le2$ and $|S|\ge13-u\ge11$. At most three corners can be required on any two ports. A private trajectory for a pair outside those two must hit every internal pair, and two switches give only three corners. Thus any three ports have at most nine requirements. Some pair lies outside the triple, so a trajectory hits all its internal requirements.

\claim{Inserting a switch} Suppose the requirements on old ports determine their trajectory up to reversal. Fix a direction. A private trajectory for a pair linking a new port $Z$ to an old one satisfies all old requirements, so we may choose this direction.

For a fixed initial sign of $Z$, each linking requirement holds at an endpoint or forces the switch of $Z$ before or after a specified old switch. Among upper bounds only the earliest can be violated alone. Among lower bounds only the latest can be violated alone. A tie prevents an isolated violation. Hence at most two requirements have private trajectories for this initial sign, at most four in all. This also applies within a projection.

\claim{A triple with at least seven requirements} Some two ports $X,Y$ have three required corners. They determine their trajectory up to reversal. Take switch order $X,Y$. Exactly four requirements involve the third port $Z$, by the lower count and the insertion bound. For each initial sign of $Z$ both types of bound must admit a private violation. In any feasible orientation the switch of $Z$ lies between those of $X$ and $Y$.

If both orientations were feasible, the lower bound in each would pair the final sign of $X$ with the initial sign of $Z$, and the upper bound would pair the initial sign of $Y$ with the final sign of $Z$. Thus both values of $Z$ would be required with the final sign of $X$ and with the initial sign of $Y$. Even after deleting the middle corner of $XY$ these four requirements force it at the switch of $Z$, contradicting its private trajectory.

Hence the triple has one trajectory up to reversal. It uses all six signs since three corners use both signs of $X,Y$ and both types of bound in a feasible orientation use both signs of $Z$. The fourth port adds at most four requirements and at least one. Thus $|S|\le11$ and $u\le1$, contradicting $|S|+u\ge13$.

\claim{Every triple has at most six requirements} Summing over the four triples counts each pair twice. This gives $|S|\le12$, enough for $u=0$.

For $u=2$ absence of both signs of one port would leave at most six requirements. If one sign is absent on each of $A,B$, every triple containing $A,B$ has at most four requirements. With all five possible pairs, the two used signs of $A,B$ would be forced together at the switch of the third port even after deleting their common pair. Thus $2|S|\le4+4+6+6=20$.

Only $u=1$, $|S|=12$ remains. Every triple has exactly six requirements, so every port occurs in six. The single used sign of $A$ is required with both signs of each of $B,C,D$. There are two requirements each on $BC,BD,CD$ since each of the three ports has four incidences outside $A$. Each pair of corners is opposite. Indeed, if $B_b$ were required with both signs of $C$, the switch of $C$ would force $B_b$ together with the used sign of $A$, depriving their pair of its private trajectory.

Opposite corners hit by a trajectory are the endpoints of its projection. They determine the sum modulo two of the initial signs on those ports. The three sums are consistent since we can delete a requirement involving $A$. Any two determine the third. After deleting either corner on $BC$, the conditions on $BD,CD$ still force both corners on $BC$ as endpoints. This final contradiction proves the claim.\qed

\clearpage
\subsection{Separate finite checks of the combinatorial proof}

The script \texttt{trojki.py} checked all $2^{12}=4096$ sets of pairs on three ports. Exactly 24 families of seven pairs are feasible and have a private trajectory for each pair. Each determines a single trajectory up to reversal and uses all six signs. With two hits, exactly 48 of the $8\cdot4^4=2048$ trajectories including waits visit both signs of every port at least twice. Each gives the path described above.

Allow all $16\cdot4!=384$ trajectories on four ports switching each port once, including trajectories forbidden by the formula. This gives a necessary condition. For each selected pair some trajectory must miss that pair and hit all others selected. Over the $4\binom42=24$ possible pairs we obtain the following maxima.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
Unused signs $u$&0&1&2&3&4&5&6&7&8\\
\midrule
Maximum pairs&12&11&10&7&6&3&1&\textemdash&0\\
\bottomrule
\end{tabular}
\end{center}
A dash means no family exists. Adding $u$ in every attainable column gives at most 12.

\claim{Two checks} The script \texttt{Sprawdzenie\_Helly.py} reproduces Table~\ref{tab:comp} by majority closure and reachable visit histograms indexed by the last state. For four ports it extends a family only while each pair still has its own private trajectory. This property is inherited under deletion.

The program \texttt{cztery.cpp} separately scans all $2^{24}=16\,777\,216$ families. Let $A(S)$ be the union of the sets of pairs missed by trajectories hitting all of $S$. Initialize each hit-mask cell with all its misses. For each successive pair $e$ and every cell $S$ omitting $e$, merge into it the contents of $S\cup\{e\}$. At the end each cell has received exactly the contributions from all its supersets, hence contains $A(S)$. Accept $R$ if $e\in A(R\setminus\{e\})$ for each $e\in R$. The two methods gave identical maxima and $1\,696\,359$ accepted families, including the empty one. They count families satisfying a necessary condition and may include feasible families.

\clearpage
\phantomsection
\pdfbookmark[1]{References}{references}

\end{document}